\documentclass[11pt,reqno,oneside]{amsart}
\usepackage[letterpaper,textwidth=6.04in,top=1.04in,bottom=1.04in,
            includeheadfoot,footskip=21pt,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,pict2e}
\usepackage[nopatch=footnote]{microtype}
\usepackage{booktabs,xcolor}
\definecolor{links}{RGB}{15,64,105}
\usepackage[unicode,colorlinks=true,linkcolor=links,citecolor=links,urlcolor=links]{hyperref}
\hypersetup{pdfauthor={Chen Yanxi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\allowdisplaybreaks[1]
\definecolor{deep}{HTML}{18374A}
\newcommand{\CA}{\mathcal C}
\newcommand{\eps}{\varepsilon}

\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\block}[1]{\par\smallskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\proofcode}{\par\begingroup\fontsize{10}{10.45}\selectfont
  \setlength{\parskip}{0pt}\setlength{\topsep}{3pt}\setlength{\partopsep}{0pt}}
\hypersetup{pdftitle={The Riemann hypothesis and the Lagarias difference on colossally abundant numbers},
pdfsubject={A monotonicity criterion for the Riemann hypothesis},
pdfkeywords={A279609, divisor sums, colossally abundant numbers, Riemann hypothesis}}
\title[The Lagarias difference on colossally abundant numbers]{The Riemann hypothesis and the Lagarias\\ difference on colossally abundant numbers}
\author{Chen Yanxi}
\date{December 18, 2026\qquad\textcopyright\ 2026 Chen Yanxi. All rights reserved for this edition}
\begin{document}
\begin{abstract}
Lagarias characterized the Riemann hypothesis by the sign of the difference
between a function of the harmonic numbers and the sum of divisors.
Gene Ward Smith asked whether the integer part of this difference is
nondecreasing along the colossally abundant numbers. We prove that this
monotonicity conjecture for sequence A279609 is equivalent to the Riemann
hypothesis. The main step is to control the change in the difference between
consecutive colossally abundant numbers. A power function supports the
divisor sum from above and agrees with it at both endpoints. Under the Riemann hypothesis,
Robin's inequality and an explicit bound for the exponent control
its derivative throughout the interval. A smooth interpolation of the harmonic
expression has strictly larger derivative. An integer interval
calculation covers the first \(6\,663\) comparisons. Among these pairs, the only decrease before
taking integer parts occurs from \(6\) to \(12\), and both integer parts are
zero. Conversely, if the Riemann hypothesis fails, Robin's oscillation theorem
forces the difference to be unbounded below even on the colossally abundant
numbers.
\end{abstract}
\maketitle

\section{Smith's conjecture}\label{intro}
For \(n\ge 1\), write \(H_n=\sum_{j=1}^n 1/j\) and
\(\sigma(n)=\sum_{d\mid n}d\). All logarithms are natural. Put
\begin{equation}\label{def}
 B(n)=H_n+e^{H_n}\log H_n,\qquad
 D(n)=B(n)-\sigma(n),\qquad F(n)=\floor{D(n)} .
\end{equation}
An integer \(n>1\) is \emph{colossally abundant} if for some \(\eps>0\),
\begin{equation}\label{ca}
 \frac{\sigma(n)}{n^{1+\eps}}\ge
 \frac{\sigma(k)}{k^{1+\eps}}\qquad\text{for all integers } k\ge 2.
\end{equation}
We call \(\eps\) a supporting parameter. Let \(\CA=\{c_1<c_2<\cdots\}\)
contain all maximizers, including ties. Since \(\sigma(n)\) is integral,
\(F(n)=\floor{B(n)}-\sigma(n)\). We use the defining formula of
Smith's sequence A279609 \cite{Smith}, so \(F(c_j)\) starts with \(0,0,0,2,6,34\).
We count by position from \(c_1=2\), whereas OEIS labels its first term 2.
In the OEIS table consulted on 15 December 2026, the 14th through 22nd values
are too small, beginning with \(81\,053\,635\) in place of
\mbox{\(F(367\,567\,200)=81\,053\,642\)}.

\begin{theorem}\label{main}
The following conditions are equivalent.
\begin{enumerate}
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
  \item[\rm (i)] The Riemann hypothesis (RH) holds.
  \item[\rm (ii)] The sequence \(F(c_j)\) is nondecreasing.
  \item[\rm (iii)] The sequence \(F(c_j)\) is eventually nondecreasing.
  \item[\rm (iv)] The values \(D(n)\), \(n\in\CA\), are bounded below.
\end{enumerate}
\end{theorem}

The distinction between \(D\) and \(F\) matters. For instance,
\(0.83<D(6)<0.84\) and \(0.32<D(12)<0.33\), although
\(F(6)=F(12)=0\). Assuming RH, we show that \(6,12\) is the only
consecutive pair on which \(D\) fails to increase strictly.

The implications \(\mathrm{(ii)}\Rightarrow\mathrm{(iii)}\Rightarrow
\mathrm{(iv)}\) are immediate since \(D\ge F\). We prove
\(\mathrm{(iv)}\Rightarrow\mathrm{(i)}\) in Section~\ref{reverse}.
Sections~\ref{exponent} and~\ref{derivatives} give
\(\mathrm{(i)}\Rightarrow\mathrm{(iii)}\) analytically. To prove monotonicity from
the first term, we also need the finite calculation in
Sections~\ref{finite} and~\ref{intervals}.
\section{Common supporting lines}\label{support}
Lagarias \cite{Lagarias} proved that RH is equivalent
to \(D(n)\ge 0\) for all positive integers, with equality only at \(1\).
Smith \cite{Smith} observed that monotonicity would imply RH and asked about
the converse. A pointwise lower bound for \(D\) alone gives no comparison
between \(D(m)\) and \(D(n)\). We shall compare the two increments
\(B(n)-B(m)\) and \(\sigma(n)-\sigma(m)\) on each consecutive pair in \(\CA\).
Robin showed that his inequality at consecutive endpoints suffices for
all intervening integers \cite{Robin,Axler}. We use the same geometry to
control a differentiable function throughout the real interval.

Set \(s_k=\log k\), \(y_k=\log(\sigma(k)/k)\). Condition \eqref{ca}
says that \(y_k-\eps s_k\) is maximal at \(n\). The maximum exists since
\(\sigma(k)/k=\sum_{d\mid k}1/d\le H_k\le1+\log k\).
The set \(\CA\) is unbounded. Indeed, \(\sigma(k)/k\) is unbounded
since every \(j\le r\) divides \(r!\), giving \(\sigma(r!)/r!\ge H_r\).
For any finite initial interval choose \(k\) with \(y_k\) larger than all
its values there. This strict comparison persists for small positive \(\eps\).

\begin{lemma}[Common support]\label{supporting}
If \(m<n\) are consecutive in \(\CA\), there are \(C,\eps>0\) such that
\begin{equation}\label{sup}
 \sigma(k)/k\le C e^{\eps s_k}\quad(k\ge 2),
 \qquad\text{with equality at } k=m,n.
\end{equation}
\end{lemma}
\begin{proof}
Take supporting parameters \(\alpha\) at \(m\) and \(\beta\) at \(n\).
Comparing the two points gives
\[
 0<\beta\le\eps:=\frac{y_n-y_m}{s_n-s_m}\le\alpha .
\]
At slope \(\eps\), both points have the same score \(y_k-\eps s_k\).
For \(k\le m\), the excess of the score at \(k\) over that at \(m\)
changes by \((\alpha-\eps)(s_k-s_m)\le0\) as the slope moves from
\(\alpha\) to \(\eps\). For \(k\ge n\) use
\((\beta-\eps)(s_k-s_n)\le0\). Any higher score would force a maximizer
strictly between \(m\) and \(n\). This contradicts consecutiveness.
Take \(C=\exp(y_m-\eps s_m)\).
\end{proof}

\begin{figure}[htbp]
\centering
\makebox[\linewidth][c]{%
\begingroup\small
\setlength{\unitlength}{1pt}
\definecolor{grid}{HTML}{D2DEE2}
\definecolor{axis}{HTML}{405B66}
\definecolor{dots}{HTML}{829CA7}
\definecolor{support}{HTML}{116464}
\definecolor{contact}{HTML}{9C411A}
\begin{picture}(438,132)
\color{grid}\linethickness{.4pt}
\put(28.0000,41.0690){\line(1,0){390}}
\put(23.0000,41.0690){\makebox(0,0)[r]{\color{axis}0.25}}
\put(28.0000,63.4828){\line(1,0){390}}
\put(23.0000,63.4828){\makebox(0,0)[r]{\color{axis}0.50}}
\put(28.0000,85.8966){\line(1,0){390}}
\put(23.0000,85.8966){\makebox(0,0)[r]{\color{axis}0.75}}
\put(28.0000,108.3103){\line(1,0){390}}
\put(23.0000,108.3103){\makebox(0,0)[r]{\color{axis}1.00}}
\color{axis}\linethickness{.6pt}
\put(28,19){\line(1,0){391}}
\put(28,19){\line(0,1){108}}
\put(428,19){\makebox(0,0){\(s\)}}
\put(18,125){\makebox(0,0){\(y\)}}
\put(72.2795,19.0000){\line(0,-1){3}}
\put(72.2795,7.0000){\makebox(0,0){1}}
\put(157.4323,19.0000){\line(0,-1){3}}
\put(157.4323,7.0000){\makebox(0,0){2}}
\put(242.5852,19.0000){\line(0,-1){3}}
\put(242.5852,7.0000){\makebox(0,0){3}}
\put(327.7380,19.0000){\line(0,-1){3}}
\put(327.7380,7.0000){\makebox(0,0){4}}
\put(412.8908,19.0000){\line(0,-1){3}}
\put(412.8908,7.0000){\makebox(0,0){5}}
\color{support}\linethickness{.45pt}
\multiput(198.7235,19.0000)(0,4){19}{\line(0,1){2}}
\multiput(335.7717,19.0000)(0,4){23}{\line(0,1){2}}
\color{dots}
\newcommand{\capoint}[2]{\put(#1,#2){\circle*{2.6}}}
\capoint{46.1501}{55.0072}\capoint{80.6766}{44.4474}\capoint{105.1735}{68.8276}
\capoint{124.1748}{35.0012}\capoint{139.7000}{80.7994}\capoint{152.8264}{30.6270}
\capoint{164.1970}{75.0132}\capoint{174.2265}{51.6236}\capoint{183.1983}{71.3533}
\capoint{191.3142}{26.4562}\capoint{198.7235}{94.6198}\capoint{205.5394}{25.2993}
\capoint{211.8499}{66.9790}\capoint{217.7248}{60.7934}\capoint{223.2204}{77.9530}
\capoint{228.3828}{23.7797}\capoint{233.2500}{87.9756}\capoint{237.8540}{23.2539}
\capoint{242.2217}{85.1737}\capoint{246.3764}{56.4191}\capoint{250.3377}{62.8082}
\capoint{254.1229}{22.4709}\capoint{257.7469}{100.8054}\capoint{261.2231}{37.9410}
\capoint{264.5628}{61.6514}\capoint{267.7765}{53.8935}\capoint{270.8733}{80.7994}
\capoint{273.8614}{21.6946}\capoint{276.7482}{97.1455}\capoint{279.5404}{21.5016}
\capoint{282.2439}{79.3875}\capoint{284.8642}{52.2484}\capoint{287.4062}{60.1318}
\capoint{289.8746}{46.9730}\capoint{292.2734}{101.7961}\capoint{294.6065}{21.0461}
\capoint{296.8774}{59.6059}\capoint{299.0893}{51.0915}\capoint{301.2452}{91.3593}
\capoint{303.3478}{20.8156}\capoint{305.3998}{92.7712}\capoint{307.4035}{20.7163}
\capoint{309.3611}{76.6286}\capoint{311.2748}{67.9697}\capoint{313.1463}{58.8229}
\capoint{314.9776}{20.5427}\capoint{316.7704}{103.7452}\capoint{318.5262}{32.2138}
\capoint{320.2465}{74.2931}\capoint{321.9328}{49.5719}\capoint{323.5863}{75.4718}
\capoint{325.2083}{20.3310}\capoint{326.8000}{90.2455}\capoint{328.3624}{42.8023}
\capoint{329.8968}{86.9850}\capoint{331.4039}{49.0461}\capoint{332.8849}{58.0467}
\capoint{334.3405}{20.1620}\capoint{335.7717}{110.9659}\capoint{337.1792}{20.1130}
\capoint{338.5638}{57.8537}\capoint{339.9263}{63.5954}\capoint{341.2673}{80.0962}
\capoint{342.5876}{41.6454}\capoint{343.8876}{88.6004}\capoint{345.1681}{19.9834}
\capoint{346.4297}{73.9522}\capoint{347.6728}{48.2630}\capoint{348.8981}{83.3251}
\capoint{350.1059}{19.9091}\capoint{351.2969}{107.9816}\capoint{352.4714}{19.8750}
\capoint{353.6300}{57.3982}\capoint{354.7730}{63.7332}\capoint{355.9009}{73.4263}
\capoint{357.0140}{38.4280}\capoint{358.1128}{87.4436}\capoint{359.1975}{19.7829}
\capoint{360.2686}{94.2990}\capoint{361.3265}{54.6375}\capoint{362.3713}{57.1677}
\capoint{363.4035}{19.7289}\capoint{364.4233}{106.5916}\capoint{365.4310}{40.1258}
\capoint{366.4270}{57.0683}\capoint{367.4114}{47.4868}\capoint{368.3846}{82.8142}
\capoint{369.3468}{19.6569}\capoint{370.2982}{104.3217}\capoint{371.2391}{37.2711}
\capoint{372.1698}{72.6433}\capoint{373.0903}{47.2938}\capoint{374.0011}{56.8948}
\capoint{374.9022}{39.6000}\capoint{375.7938}{105.1797}\capoint{376.6763}{19.5747}
\capoint{377.5496}{68.5659}\capoint{378.4141}{59.4246}\capoint{379.2700}{88.1135}
\capoint{380.1172}{19.5385}\capoint{380.9562}{85.9239}\capoint{381.7870}{19.5214}
\capoint{382.6097}{81.6574}\capoint{383.4246}{72.7652}\capoint{384.2317}{56.6831}
\capoint{385.0313}{19.4892}\capoint{385.8234}{104.0659}\capoint{386.6082}{19.4739}
\capoint{387.3859}{79.1543}\capoint{388.1565}{46.8383}\capoint{388.9202}{89.9247}
\capoint{389.6771}{19.4451}\capoint{390.4274}{85.3981}\capoint{391.1711}{38.8169}
\capoint{391.9083}{71.8671}\capoint{392.6393}{58.2678}\capoint{393.3640}{56.5141}
\capoint{394.0826}{35.7515}\capoint{394.7951}{117.1514}
\color{support}\linethickness{1.15pt}
\Line(33.9607,74.9682)(414.5939,120.3672)
\color{contact}
\put(198.7235,94.6198){\circle*{5.8}}
\put(197.7235,105.6198){\makebox(0,0){\(k=12\)}}
\put(335.7717,110.9659){\circle*{5.8}}
\put(334.7717,121.9659){\makebox(0,0){\(k=60\)}}
\color{deep}
\put(46.1501,55.0072){\circle*{3.9}}
\put(52.1501,61.0072){\makebox(0,0)[l]{2}}
\put(139.7000,80.7994){\circle*{3.9}}
\put(133.7000,71.7994){\makebox(0,0)[r]{6}}
\put(394.7951,117.1514){\circle*{3.9}}
\put(399.7951,127.1514){\makebox(0,0)[l]{120}}
\end{picture}
\endgroup
}
\caption{The points \((s_k,y_k)\) for
\(2\le k\le120\). The line through the points for \(12\) and \(60\)
has slope \(\log(6/5)/\log5\).}
\end{figure}

\begin{lemma}[Transfer of an upper bound]\label{transfer}
Suppose \(q\) is concave on \([s_m,s_n]\) and
\(\sigma(j)/j\le q(s_j)\) at \(j=m,n\) in Lemma~\ref{supporting}.
Then \(Ce^{\eps s}\le q(s)\) throughout the interval.
In particular, \(\sigma(k)/k\le q(s_k)\) for every integer \(m\le k\le n\).
\end{lemma}
\begin{proof}
The convex function \(Ce^{\eps s}-q(s)\) is nonpositive at each endpoint,
hence throughout the interval. Now apply \eqref{sup}.
\end{proof}
\section{If the Riemann hypothesis fails}\label{reverse}
Write \(K=e^\gamma\), where \(\gamma\) is Euler's constant. We use two
results of Robin \cite{Robin}, in the form stated by Lagarias
\cite[Propositions 3.1 and 3.2]{Lagarias}. If RH holds, then
\begin{equation}\label{robin}
 \frac{\sigma(k)}{k}\le K\log s_k\qquad(k>5040).
\end{equation}
This is the weak form of Robin's strict inequality. If RH fails, there
exist \(c>0\) and \(0<\beta<1/2\) such that infinitely many integers \(k\)
satisfy
\begin{equation}\label{osc}
 \frac{\sigma(k)}{k}\ge K\log s_k+
                  c\,\frac{\log s_k}{s_k^\beta}.
\end{equation}
The integers supplied by \eqref{osc} need not be assumed to belong to
\(\CA\). We first bound the possible error in replacing \(B(k)/k\) by
the main term in \eqref{robin}.

\begin{lemma}\label{Bupper}
For \(s=\log k\ge10\) one has
\(B(k)/k\le K(\log s+2/s)\).
\end{lemma}
\begin{proof}
The sequences \(H_k-\log k\) and \(H_k-\log(k+1)\) decrease and increase,
respectively, to \(\gamma\). This follows by integrating \(1/t\) over
successive unit intervals. Thus
\begin{equation}\label{rho}
 H_k=s+\gamma+\rho_k,\qquad
 0\le\rho_k\le\log(1+1/k)\le e^{-s}.
\end{equation}
Since \(H_k\le s+1\), we have \(\log H_k\le\log s+1/s\).
Also \(e^{\rho_k}\le1+e^{-s}\), by the middle bound in \eqref{rho}.
Using \(K\ge1\) gives
\[
 \frac{B(k)}{k}
 \le K\left[\log s+\frac1s+
 e^{-s}\left(s+1+\log s+\frac1s\right)\right]
 \le K\left(\log s+\frac2s\right).
\]
For the last step use \(s+1+\log s+1/s\le 4s\) and \(e^s\ge s^4/24\ge4s^2\).
\end{proof}

\begin{proposition}\label{bad}
If RH fails, there are \(b>0\) and \(0<\beta<1/2\) such that
\[
 D(n)<-b\,n\,\frac{\log\log n}{(\log n)^\beta}
 \qquad\text{for infinitely many } n\in\CA .
\]
\end{proposition}
\begin{proof}
Take \(c,\beta\) from \eqref{osc} and put
\(q(s)=K\log s+(c/2)s^{-\beta}\log s\). This function is eventually
strictly concave, since
\[
 s^2 q''(s)=-K+\frac{c}{2s^\beta}
   \bigl(\beta(\beta+1)\log s-2\beta-1\bigr)\longrightarrow -K.
\]
If \(\sigma(n)/n\le q(s_n)\) for every sufficiently large \(n\in\CA\),
Lemma~\ref{transfer} would extend the bound to every sufficiently large
integer, contradicting \eqref{osc}. Thus infinitely many \(n\in\CA\)
exceed this bound. At those points Lemma~\ref{Bupper} gives
\[
 \frac{D(n)}{n}<
 \frac{2K}{s_n}-\frac{c}{2}\frac{\log s_n}{s_n^\beta}
 \le -\frac{c}{4}\frac{\log s_n}{s_n^\beta}
\]
for all sufficiently large \(n\), because \(s^{1-\beta}\log s\to\infty\).
Take \(b=c/4\).
\end{proof}
This proves \(\mathrm{(iv)}\Rightarrow\mathrm{(i)}\) of Theorem~\ref{main}.
\section{An explicit bound for the supporting parameter}\label{exponent}
For a prime \(p\) and an integer \(a\ge1\), define
\begin{equation}\label{rpa}
 r_{p,a}=\frac{\log(1+1/(p+\cdots+p^a))}{\log p}.
\end{equation}
Write \(\nu_p(n)\) for the exponent of \(p\) in \(n\). Multiplicativity and
\(\sigma(p^a)=p\sigma(p^{a-1})+1\) give
\begin{equation}\label{layers}
 y_n-\eps s_n
 =\sum_{p\mid n}\ \sum_{a=1}^{\nu_p(n)}(r_{p,a}-\eps)\log p.
\end{equation}
For fixed \(p\) these rates decrease strictly to zero, and \(r_{p,1}\)
decreases strictly with \(p\). Thus only finitely many terms can be
nonnegative at a given \(\eps>0\). If \(\eps<r_{2,1}\), a maximizer takes
all positive terms, any subset of the zero terms and no negative terms.
These choices form an initial segment for each prime. If
\(\eps\ge r_{2,1}\), the unique maximizer among integers at least \(2\) is
\(2\), since the first contribution \(\log(1+1/p)-\eps\log p\) decreases
strictly with \(p\), and every later contribution is negative.

We need a numerical parameter bound valid at a specified threshold.
The estimate below counts prime powers by exponent, as in the analysis of
colossally abundant numbers in \cite[Lemma 3]{CNS}.

\begin{lemma}\label{bigprime}
If \(L=\log n\ge 65536\), some prime \(p\mid n\) satisfies
\[
 p^{\nu_p(n)}\log p>\tfrac23 L\log L .
\]
\end{lemma}
\begin{proof}
We use \(\vartheta(x)=\sum_{p\le x}\log p\le x\log4\) for \(x\ge1\).
Indeed, \(P(r)=\prod_{p\le r}p\le4^r\) by induction. This is clear for
\(r=1,2\) and \(P(r)=P(r-1)\) for even \(r\ge4\). For \(r=2j+1\), the
primes in \((j+1,2j+1]\) have product dividing \(\binom{2j+1}{j}\le4^j\),
since the two central coefficients are equal. Multiply by \(P(j+1)\)
to finish the induction, then set \(r=\floor{x}\).

Let \(Y=\sqrt L\). We have \(Y\ge256\), \(10<\log L\le 3Y/64\) and
\(\log4<1.39\), using \(0.690<\log2<0.695\) and the decrease of
\((\log L)/\sqrt L\). Suppose \(p^a\log p\le(2/3)L\log L\) whenever
\(p^a\Vert n\), where \(a=\nu_p(n)>0\). Then
\[
 p\le 7L/10,\qquad
 p\le 6Y/5\ \ (a\ge2),\qquad
 p\le Y/5\ \ (a\ge3).
\]
For the first bound use \(\log(10/7)\le3/7\) and
\(0.7(\log L-3/7)>(2/3)\log L\).
Failure of the second would give \(p^2>4L/3\) and
\(\log p>(\log L)/2\). Failure of the third would give
\(p^3>Y^3/125>2L\) and \(\log p>(\log L)/3\), since \(Y>125\).

Also \(p^a\le L^2\) by \(\log p>1/2\) and \(\log L\le L/2\).
Bound the first two occurrences of each prime using \(\vartheta\), and
the remaining occurrences by \(2\log L\) for each of at most \(Y/5\) primes.
Then
\begin{align*}
 L&\le\vartheta(7L/10)+\vartheta(6Y/5)+(2Y/5)\log L\\
 &\le\left[1.39\left(\frac7{10}+\frac6{5\cdot256}\right)
           +\frac25\cdot\frac3{64}\right]L
 =0.998265625\,L<L ,
\end{align*}
a contradiction.
\end{proof}

\begin{corollary}\label{cap}
If \(n\in\CA\) and \(L=\log n\ge65536\), then every supporting
parameter \(\eps\) of \(n\) satisfies
\begin{equation}\label{epsest}
 \eps L\log L<3/2 .
\end{equation}
\end{corollary}
\begin{proof}
Choose \(p\) as in Lemma~\ref{bigprime}, and put \(a=\nu_p(n)\).
Since \(n>2\), the last selected term at \(p\) in \eqref{layers} is
nonnegative. Hence
\(\eps\log p\le\log(1+1/(p+\cdots+p^a))\le1/p^a\).
Now apply the lemma.
\end{proof}
\section{Comparing derivatives between consecutive endpoints}\label{derivatives}
For \(x>0\), put
\[
 h(x)=\sum_{j=1}^{\infty}\left(\frac1j-\frac1{j+x}\right),
 \qquad G(x)=h(x)+e^{h(x)}\log h(x).
\]
Telescoping gives \(h(k)=H_k\) at each positive integer. On any compact
subinterval with upper endpoint \(v\), the terms and their derivatives
are bounded in absolute value by \(v/j^2\) and \(1/j^2\), respectively.
Termwise differentiation and integral comparison give
\begin{equation}\label{hprime}
 \frac1{x+1}\le h'(x)=\sum_{j=1}^{\infty}(x+j)^{-2}\le\frac1x .
\end{equation}
Thus \(h(x)-\log x\) is nonincreasing and tends to \(\gamma\) along
the integers, so \(h(x)\ge\log x+\gamma\).

\begin{lemma}\label{smooth}
For \(s=\log x\ge100\) one has
\begin{equation}\label{Gprime}
 G'(x)>K\left(\log s+\frac{151}{100s}\right).
\end{equation}
\end{lemma}
\begin{proof}
The constants in this proof and Lemma~\ref{bigprime} follow from short
rational sums. We have
\(H_{32}>4.058\) and \(\sum_{j=0}^{12}3.497^j/j!>33\), so
\(1>\gamma\ge H_{32}-\log 33>0.56\). Also
\[
 \frac{56}{81}=2\left(\frac13+\frac1{81}\right)<\log2
 \le\frac{56}{81}+\frac{2}{5\cdot3^5(1-1/9)}<0.695,
\]
by the series of \(\log((1+z)/(1-z))\) at \(z=1/3\).

Write \(u=h(x)\). The function \(\log t+1/t\) is nondecreasing for
\(t\ge1\). Since \(u\ge s+\gamma\) and \(\log(1+t)\ge t/(1+t)\)
for \(t\ge0\),
\[
 \log u+1/u\ge\log s+\frac{1+\gamma}{s+\gamma}
 >\log s+\frac{152}{100s},
\]
where \(1.56/1.01>1.52\). Using \eqref{hprime} and \(e^u\ge Kx\), we get
\[
 G'(x)=h'(x)\bigl[1+e^u(\log u+1/u)\bigr]
 >K\,\frac{x}{x+1}\left(\log s+\frac{152}{100s}\right).
\]
Set \(A=\log s+151/(100s)\le s\). As \(x=e^s\ge s^4/24\ge100s^2\),
we have \(x/(100s)\ge A\), or \(x(A+1/(100s))\ge(x+1)A\).
This gives \eqref{Gprime}.
\end{proof}

\begin{proposition}[Growth on the tail]\label{tail}
Assume \eqref{robin}. If \(m<n\) are consecutive in \(\CA\),
\(\log m\ge100\) and \(\log n\ge65536\), then
\begin{equation}\label{growth}
 D(n)-D(m)>\frac{K(n-m)}{100\log n}.
\end{equation}
\end{proposition}
\begin{proof}
Take \(C,\eps\) from Lemma~\ref{supporting} and put \(P(x)=Cx^{1+\eps}\).
We have \(P(m)=\sigma(m)\) and \(P(n)=\sigma(n)\). Both endpoints
exceed \(5040\). Apply Lemma~\ref{transfer} with \(q(s)=K\log s\),
using \eqref{robin} only at those endpoints. Thus
\[
 \frac{P(x)}x=Ce^{\eps s}\le K\log s
 \qquad(m\le x\le n,\ s=\log x).
\]
Since \(\eps\) supports \(n\) and \(s\log s\) increases for \(s\ge100\),
Corollary~\ref{cap} gives \(\eps s\log s<3/2\) throughout. Hence
\[
 P'(x)=(1+\eps)\frac{P(x)}x
 \le K(\log s+\eps\log s)<K\left(\log s+\frac{3}{2s}\right).
\]
Subtract this from \eqref{Gprime}. We obtain
\(G'(x)-P'(x)>K/(100s)\ge K/(100\log n)\).
Integration gives \eqref{growth}, since \(G-P=D\) at both endpoints.
\end{proof}
As \(\CA\) is unbounded, \eqref{growth} proves eventual monotonicity
under RH. Together with Proposition~\ref{bad}, this establishes the
equivalence of (i), (iii) and (iv) independently of the finite calculation.
\section{Exhausting the initial segment}\label{finite}
It remains to connect the first term to the range of
Proposition~\ref{tail}. We give the precise finite assertion first.
\begin{lemma}[Finite verification]\label{prefix}
There is a \(v\in\CA\) with
\begin{equation}\label{last}
 65587.8090<\log v<65587.8091,\qquad \log(2v)>65588 .
\end{equation}
There are \(6\,664\) members of \(\CA\) in \([2,v]\), and every member
above \(v\) is divisible by \(v\). On these first \(6\,664\) terms,
\(D\) increases strictly at each step except \(6\) to \(12\), where
\(F(6)=F(12)=0\).
\end{lemma}

\block{The cutoff}
Take \(T=65536\) and \(\tau=\log(1+1/T)/\log T\).
For \(p>T\), we have \(r_{p,a}\le r_{p,1}<\tau\), uniformly in \(p,a\)
by comparison with \(T+1\). For each prime \(p\le T\) we need only
the largest unselected rate. If \(u\) is the current integer, set
\(b_p=\sigma(p^{\nu_p(u)})\). The next rate for \(p\) is
\begin{equation}\label{rate}
 R_p=r_{p,\nu_p(u)+1}=\frac{\log(1+1/(p b_p))}{\log p}.
\end{equation}
Initially \(u=S=1\), where \(S=\sigma(u)\), and every \(b_p=1\).

\block{Ordering the rates}
Enclose each \(R_p\) in \([L_p,U_p]\) and the cutoff in
\([\underline\tau,\overline\tau]\). Store the primes in a heap ordered
by decreasing \(U_p\). If the largest upper endpoint is below
\(\underline\tau\), stop. Otherwise remove its prime \(p\) and require
\begin{equation}\label{separation}
 L_p>\max\bigl\{\overline\tau,\ \max_{q\ne p}U_q\bigr\},
\end{equation}
where \(q\) ranges over the other stored primes. The new heap maximum
gives exactly the second bound. If the comparison fails, the calculation
aborts. With \(b=b_p\), update
\[
 u\gets pu,\qquad S\gets(S/b)(pb+1),\qquad b_p\gets pb+1
\]
and reinsert \(p\) with its new rate. Multiplicativity gives \(b\mid S\)
and shows that the new \(S\) is \(\sigma\) of the new \(u\).

\block{Exhaustiveness}
Write \(\lambda_1,\ldots,\lambda_M\) for the successive selected rates
and \(u_i\) for the product after \(i\) selections, with \(u_0=1\) and
\(u_M=v\). For each prime the rates decrease strictly to zero, so only
finitely many exceed \(\tau\). By \eqref{separation} and the stopping test,
\[
 \lambda_1>\cdots>\lambda_M>\tau>
 \sup\{r_{p,a}:(p,a)\text{ was not selected}\}.
\]
For \(\lambda_{i+1}<\eps<\lambda_i\), with \(\lambda_{M+1}=\tau\),
formula \eqref{layers} gives the unique maximizer \(u_i\).
At \(\eps=\lambda_i\) only the \(i\)-th term is optional, giving
\(u_{i-1},u_i\) after excluding \(1\). At or above \(\lambda_1\) only
\(2\) qualifies. At \(\tau\) only \(v\) qualifies, and for
\(0<\eps<\tau\) every selected term is compulsory. This proves that
the enumeration misses no element up to \(v\) and that \(v\) divides
each subsequent element. No assumption about ties beyond \(v\) is needed.
\section{An integer certificate for the comparisons}\label{intervals}
Let \(Q=2^{96}\). An integer pair \((a,b)\) represents
\([a/Q,b/Q]\). Round each lower endpoint down and each upper endpoint
up. Add intervals endpoint by endpoint and subtract using opposite
endpoints. For products of nonnegative intervals the new numerators are
\(\floor{ac/Q},\lceil bd/Q\rceil\), with \((c,d)\) the second pair.
For their quotient with \(c>0\) they are
\(\floor{Qa/d},\lceil Qb/c\rceil\). Multiplication by a nonnegative rational uses the same directed rounding,
even when the interval contains negative values. Only subtraction and
such scaling need to handle signed differences. Each operation therefore
preserves enclosure.

\block{Logarithms}
For rational \(x\ge1\), write \(x=2^j w\), \(1\le w\le2\), by comparing
bit lengths and adjusting \(j\) once if necessary. With
\(z=(w-1)/(w+1)\in[0,1/3]\), the integrated geometric series gives
\begin{equation}\label{logseries}
 0\le\log w-2\sum_{i=0}^{39}\frac{z^{2i+1}}{2i+1}
 \le\frac{2z^{81}}{81(1-z^2)}
 \le\frac{9}{4\cdot81\cdot3^{81}}<\frac1Q .
\end{equation}
Add one unit to the upper numerator. The same formula at \(w=2\)
supplies \(\log2\). Add \(j\log2\) to the interval for \(\log w\).
For an interval input evaluate its endpoints separately.

\block{Exponentials and harmonic numbers}
For \(0\le x\le16\), put \(t=x/16\). The remainder after
\(\sum_{i=0}^{32}t^i/i!\) is at most
\((1/33!)/(1-1/34)<2/33!<1/Q\).
Add one unit to the upper numerator, then square the interval four times.
The program checks that the arguments are in range.

Compute \(H_j\) by interval summation up to \(T\). By \eqref{rho},
\(H_T-\log(T+1)\le\gamma\le H_T-\log T\). For \(k>5040\), enclose
\(w_k=H_k-\log k\) between \(\gamma\) and \(\gamma+1/k\), then use
\(H_k=\log k+w_k\). We evaluate
\begin{equation}\label{normalized}
 d(k)=\frac{D(k)}k=\frac{H_k}k+e^{w_k}\log H_k-\frac{\sigma(k)}k .
\end{equation}
For \(k\le5040\) use the computed \(H_k\) and replace \(e^{w_k}\)
by \(e^{H_k}/k\). This normalization keeps the exponential arguments
small even when \(k\) has tens of thousands of digits.

\begin{proof}[Proof of Lemma~\ref{prefix}]
The program in Appendix~\ref{code} implements the preceding operations.
The sieve removes every composite at the iteration for its least prime
factor. For each step \(u\mapsto pu\) after reaching \(2\), the test
\[
 \underline d(pu)-\overline d(u)/p>0
\]
implies \(D(pu)>D(u)\) upon multiplication by \(pu\). If the test fails, the program checks
\[
 F(u)\le\floor{u\,\overline d(u)}\le
 \floor{pu\,\underline d(pu)}\le F(pu),
\]
where the outer inequalities follow from enclosure. The run gives the following exact counts
and lower bounds. Both margins are in units of \(1/Q\).
\begin{center}
\small
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Value\\
\midrule
Primes at most \(T\) & \(6\,542\)\\
Members of \(\CA\) from \(2\) through \(v\) & \(6\,664\)\\
Consecutive comparisons & \(6\,663\)\\
Strict increases certified before flooring & \(6\,662\)\\
Minimum separation in \eqref{separation} & \(987584540354195445\)\\
Minimum positive lower bound for \(d(pu)-d(u)/p\) & \(207516212545245383375996374\)\\
\bottomrule
\end{tabular}
\end{center}
\noindent
For the final integer \(v\) the computation gives
\begin{align*}
 Q\,\underline{\log v}&=5196401592132500701907068125194283,\\
 Q\,\overline{\log v}&=5196401592132500701907068129452362.
\end{align*}
These imply the bounds for \(\log v\) in \eqref{last}. The lower bound
for \(\log(2v)\) also follows by adding \(\log2>0.690\).
Finally, the intervals at the first three members give
\[
 0.31<D(2)<0.32,\qquad 0.83<D(6)<0.84,\qquad 0.32<D(12)<0.33 .
\]
The sole fallback comparison is \(6\) to \(12\), with both floors zero.
The ordering and exhaustiveness argument of Section~\ref{finite} now
proves the lemma.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Assume RH and take consecutive \(m<n\) in \(\CA\).
If \(n\le v\), use Lemma~\ref{prefix}. If \(n>v\), then \(m\ge v\)
by consecutiveness, so Proposition~\ref{tail} and \eqref{last} give
\(D(n)>D(m)\). In either case \(F(m)\le F(n)\).
This proves \(\mathrm{(i)}\Rightarrow\mathrm{(ii)}\), completing the cycle.
\end{proof}
\section{Reproducibility and formal verification}\label{rep}
\block{Integer calculation}
Download \href{https://github.com/yxchen-leo/A279609-RH/blob/main/verification/verify.py}{\texttt{verify.py}} from the \href{https://github.com/yxchen-leo/A279609-RH}{project repository} or copy the three code blocks of Appendix~\ref{code} in order.
Run \texttt{python -I verify.py} with Python 3.10 or later. The program
uses only the standard library. It initializes the sequence at \(2\) and
checks \(6\,663\) transitions. Encoding each multiplier in two bytes,
least significant byte first, gives the same list as in
\texttt{A279609.lean}. Its SHA-256 digest is
\begin{center}
\small\texttt{fb0a6bbe4e119ce4751a633152baf87ac442bc6d6f9bec6deb2b84a611cd9060}
\end{center}

\block{Lean verification}
The companion file \texttt{Paper.lean} follows the proof above.
Its theorem \texttt{A279609Paper.main} and the earlier
\texttt{A279609Equivalence.main} each give all three equivalences of
Theorem~\ref{main} with Mathlib's \texttt{RiemannHypothesis}.
The \href{https://github.com/yxchen-leo/A279609-RH/tree/main/lean}{Lean sources on \texttt{main}} use Lean 4.35.0,
\href{https://github.com/leanprover-community/mathlib4}{Mathlib \texttt{56a00585}}
and a port of Whidden's formalization \cite{Whidden}.
The Lake manifest records the dependency versions.
The two main theorems depend only on \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.

\block{Counting all maximizers}
For \(u>1\), write \(R_q(u)=r_{q,\nu_q(u)+1}\).
In \texttt{Finite.lean}, the proof of Lemma~\ref{prefix} carries a
divisibility invariant along the list. At a selected product \(u\), every larger
CA number is divisible by \(u\), as is every maximizer at a parameter
below the last selected rate. The invariant starts at \(2\).
Suppose the next selection is \(p\) and put \(e=R_p(u)\).
A maximizer at \(e\) is a multiple of \(u\), and all unused rates
after this selection are strictly below \(e\).
Thus the maximizer divides \(up\) by \eqref{layers}.
Only \(u,up\) are possible, and their scores agree.
At a smaller parameter \(u\) loses to \(up\).
Every larger CA number must take the \(p\)-layer, since it takes
some new layer and \(R_p(u)\) strictly dominates the other choices.
This proves the invariant at \(up\) and rules out intermediate CA
numbers. Induction gives the cardinality of \(\CA\cap[2,v]\).
The strict comparisons of \(D\) and the exceptional decrease are
verified separately.

\block{The integer table}
\texttt{NumericalTable.lean} checks the two margins in
Section~\ref{intervals} in fourteen blocks following the first three
products. It compares consecutive rate intervals on the certified
list. Successive primes differ, so the next winner is the largest
remaining competitor after removal of the current winner. The cutoff
also enters every comparison. Both minima occur at the last selection,
which multiplies by \(2\). Lean recomputes the two numerators for
\(\log v\). The independent Python check compares the appendix with
the distributed program and the full list with the Lean input.
The kernel proof of Lemma~\ref{prefix} uses separate inequalities. It is independent of the Python implementation
and the hash comparison.

\block{Robin's bound and growth}
\texttt{A279609Robin.equation4} proves \eqref{robin} under RH.
Direct divisor sums cover \(5041\le k<7560\), and \cite{Whidden}
covers \(7560\le k<720720\).
Lean checks \(857\) further transitions past \(v\) to an endpoint \(w\)
with \(\log w\ge74500\). The extended list supplies the remaining
finite CA bounds, and \cite{Whidden} supplies the large-height bound.
Lemma~\ref{transfer}, starting from the CA number \(55440\), covers
intervening integers. For \eqref{growth},
\texttt{A279609Growth.equation12} assumes \eqref{robin} and applies it
only at the two endpoints. The resulting bounds suffice for
\texttt{growth\_of\_endpoints}.
The separate proof of eventual monotonicity starts at log-height
\(74500\) and needs no finite calculation.

\block{Oscillation}
\texttt{A279609Converse.proposition5} independently proves Proposition~\ref{bad} with
\(b=1\). If RH fails, the Nicolas--Landau result in \cite{Whidden}
gives \(c>0\) and \(0<a<1/2\) such that
\(\sigma(n)/n-K\log s\ge c x^{-a}\) for arbitrarily large \(x\),
where \(n=\operatorname{lcm}(1,\ldots,\floor{x})\) and \(s=\log n\ge x/8\).
Choose \(a<t<\beta<1/2\). For \(s\ge1\),
\[
 K\log s+\frac{1}{2s^t}\le K\log(s+s^{1-t})\le K\log s+\frac{K}{s^t}.
\]
If only finitely many CA numbers satisfied the conclusion, then
\(\sigma(n)/n\le K\log s+24/s+(\log s)/s^\beta\) on the remaining
tail by the harmonic bound in \cite{Whidden}. The last two terms sum
to \(o(s^{-t})\). The middle function in the display is concave, so
Lemma~\ref{transfer} extends its upper bound to all large integers.
This contradicts the excursions since \(K/s^t=o(x^{-a})\).
The direct proof of \(\mathrm{(iv)}\Rightarrow\mathrm{(i)}\) uses a
constant shift of \(s\) in the logarithm.

\block{How the two converse arguments fit together}
In \texttt{Analytic.lean}, the transfer argument of Section~\ref{reverse}
takes \eqref{osc} as input and preserves its exponent, with \(b=c/4\).
The Lean derivation of \eqref{osc} itself starts from the independent
Nicolas--Landau argument above, using \(B(n)/n\ge K\log\log n\) for
\(n\ge3\). Thus no step assumes the conclusion of its own proof.
The file \texttt{Background.lean} also derives Lagarias's criterion
in Section~\ref{support}. A direct check covers \(2\le n\le5040\),
and \eqref{robin} together with the harmonic lower bound gives
\(D(n)>0\) above that range under RH.

\block{Checking the statements}
From the \texttt{lean} directory, run \texttt{lake build +Challenge:olean +Solution:olean},
then \texttt{lake env lean Paper.lean} to display the statements and their axioms.
The \href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/48951771758}{Palomar check} compares \texttt{A279609Registry.criteria} in \texttt{Solution.lean}
with an independent statement of Theorem~\ref{main}.

\block{Provenance and use of AI}
\href{https://github.com/lefttosolve2/open-math-agents/pull/124977}{\texttt{rantech-za}}
contributed the Lean statement. The original reduction and proofs of
H1, H2 and H4 are in
\href{https://github.com/lefttosolve2/open-math-agents/pull/227278}{\texttt{yxchen-leo}'s contribution to Left to Solve}.
OpenAI Codex helped develop the arguments, generate and test the Lean
and Python code, and write most of the English text. Chen Yanxi has
checked and understood part of the manuscript. The remaining parts
have not undergone human mathematical verification.

\clearpage
\appendix
\section{Integer verification program}\label{code}
\subsection{Rational intervals and logarithms}
\proofcode
\begin{verbatim}
"""A279609: independent integer certificate. Run with Python 3.10+."""
from functools import cache
from hashlib import sha256
from heapq import heapify, heappop, heappush
from math import factorial, isqrt
Q, T = 2**96, 65536
def check(ok):
    if not ok:
        raise ArithmeticError("uncertified comparison")
def up(a, b):
    return -((-a) // b)
def rat(a, b=1):
    check(b > 0)
    return a*Q // b, up(a*Q, b)
def add(x, y):
    return x[0]+y[0], x[1]+y[1]
def sub(x, y):
    return x[0]-y[1], x[1]-y[0]
def scale(x, a, b=1):
    check(a >= 0 and b > 0)
    return x[0]*a // b, up(x[1]*a, b)
def mul(x, y):
    check(x[0] >= 0 and y[0] >= 0)
    return x[0]*y[0] // Q, up(x[1]*y[1], Q)
def mant(a, b):
    check(0 < b <= a <= 2*b)
    z = rat(a-b, a+b)
    z2, term, total = mul(z, z), z, (0, 0)
    for j in range(40):
        total = add(total, scale(term, 2, 2*j+1))
        term = mul(term, z2)
    return total[0], total[1]+1
LOG2 = mant(2, 1)
def logq(a, b=1):
    check(a >= b > 0)
    k = a.bit_length() - b.bit_length()
    if a < (b << k):
        k -= 1
    return add(scale(LOG2, k), mant(a, b << k))
\end{verbatim}
\endgroup

\clearpage
\subsection{Exponentials, prime rates and normalized differences}
\proofcode
\begin{verbatim}
def expi(x):
    check(0 <= x[0] <= x[1] <= 16*Q)
    t = scale(x, 1, 16)
    term = total = rat(1)
    for j in range(1, 33):
        term = scale(mul(term, t), 1, j)
        total = add(total, term)
    y = total[0], total[1]+1
    for _ in range(4):
        y = mul(y, y)
    return y
@cache
def logp(p):
    return logq(p)
def rate(p, s):
    d = p*s
    a, b = logq(d+1, d)
    l, h = logp(p)
    check(a > 0 and l > 0)
    return a*Q // h, up(b*Q, l)
def primes():
    flag = [True]*(T+1)
    for p in range(2, isqrt(T)+1):
        if flag[p]:
            for j in range(p*p, T+1, p):
                flag[j] = False
    return [p for p in range(2, T+1) if flag[p]]
def normalized(n, sigma, H, gamma):
    if n <= 5040:
        h, w = H[n], scale(expi(H[n]), 1, n)
    else:
        r = add(gamma, (0, up(Q, n)))
        h, w = add(logq(n), r), expi(r)
    lh = logq(h[0], Q)[0], logq(h[1], Q)[1]
    return sub(add(scale(h, 1, n), mul(w, lh)), rat(sigma, n))
def entry(p, s):
    lo, hi = rate(p, s)
    return -hi, p, s, lo
\end{verbatim}
\endgroup

\clearpage
\subsection{Enumeration and verification of the comparisons}
\proofcode
\begin{verbatim}
def verify():
    check(9*Q < 4*81*3**81 and 2*Q < factorial(33))
    H = [(0, 0)]
    for j in range(1, T+1):
        H.append(add(H[-1], rat(1, j)))
    gamma = sub(H[T], logq(T+1))[0], sub(H[T], logq(T))[1]
    check(56*Q < 100*gamma[0] and gamma[1] < Q)
    check(690*Q < 1000*LOG2[0] and 1000*LOG2[1] < 695*Q)
    cutoff = rate(T, 1)
    heap = [entry(p, 1) for p in primes()]
    heapify(heap)
    n = sigma = 1
    previous, trace, floors = None, [], []
    margin = separation = Q
    small = {}
    while -heap[0][0] >= cutoff[0]:
        _, p, s, lo = heappop(heap)
        sep = lo - max(cutoff[1], -heap[0][0])
        check(sep > 0)
        separation = min(separation, sep)
        quotient, rem = divmod(sigma, s)
        check(rem == 0)
        s = p*s+1
        n, sigma = n*p, quotient*s
        heappush(heap, entry(p, s))
        trace.append(p)
        gap = normalized(n, sigma, H, gamma)
        if n in (2, 6, 12):
            small[n] = scale(gap, n)
        if previous is not None:
            delta = gap[0] - up(previous[1], p)
            if delta > 0:
                margin = min(margin, delta)
            else:
                a, b = scale(previous, n//p), scale(gap, n)
                check(a[1]//Q <= b[0]//Q)
                floors.append((n//p, n, a[1]//Q, b[0]//Q))
        previous = gap
    for k, j in [(2, 31), (6, 83), (12, 32)]:
        a, b = small[k]
        check(j*Q < 100*a <= 100*b < (j+1)*Q)
    check(len(heap) == 6542 and len(trace) == 6664)
    check(floors == [(6, 12, 0, 0)] and 10000*margin > 24*Q)
    a, b = logq(n)
    check(655878090*Q < 10000*a <= 10000*b < 655878091*Q)
    check(logq(2*n)[0] > 65588*Q)
    data = b"".join(p.to_bytes(2, "little") for p in trace[1:])
    print("primes, states, strict:", len(heap), len(trace), len(trace)-2)
    print("exception:", floors, "terminal bits:", n.bit_length())
    print("margin, separation:", margin, separation)
    print("log(v) numerators:", a, b)
    print("SHA256:", sha256(data).hexdigest())
if __name__ == "__main__":
    verify()
\end{verbatim}
\endgroup
\end{document}